\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}

\newcommand{\Qbar}{\overline{\QQ}}

\newcommand{\Zl}{\ZZ_\ell}

\newcommand{\SO}{\mathrm{SO}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\CH}{\mathrm{CH}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\DeclareMathOperator{\per}{per}

\DeclareMathOperator{\specmap}{sp}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\vI}{\mathfrak v}
\newcommand{\Ring}{\ZZ[1/2]}
\begin{document}
\title[Specialisation tests for a K3 volume]{Specialisation tests for the integral volume class\\ of a K3 surface of Picard rank fifteen}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}
\date{1 January 2027}
\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Specialisation tests for the integral volume class of a K3 surface of Picard rank fifteen}}
\begin{abstract}
For a specific K3 surface of transcendental rank seven we express the
odd volume ideal over its orientation field as the image of an explicit
linear intersection map in characteristic $47$. A line splitting
on the double cover gives two disjoint rational curves. Their
difference together with Frobenius graphs recovers every horizontal
volume coefficient up to a known normalisation and a common sign. A second test uses just
two self-intersections in characteristic $11$, with no auxiliary divisor.
It measures the square of each volume coefficient up to an odd-adic unit
simultaneously at all odd primes. The calculation rests on a general
criterion for permanents of powers of an endomorphism over a discrete
valuation ring. The tests remove the factorial in invariant contractions.
Their input still has to be a cycle in characteristic zero. The
existence of a primitive such cycle remains open here.
\end{abstract}
\maketitle
\tableofcontents

\section{The ideal and the two tests}
Let $S$ over $\QQ$ be the minimal smooth projective resolution of the double cover
of $\PP^1\times\PP^1$ with affine equation
\begin{equation}\label{eq:surface}
 w^2=f(x,y)=x(x-3)(y-1)(y-3)(x^2+y^2-xy-3).
\end{equation}
Put $R=\Ring$ and $E=\QQ(\sqrt{-6})$, with fixed embeddings
$E\subset\Qbar\subset\CC$. We write $S_E$ for base extension to $E$.
Here $\CH^k$ denotes codimension-$k$ cycles modulo rational equivalence.
Write $\iota$ for the deck involution. Both on Chow groups with $R$
coefficients and on cohomology, put $\pi=(1-\iota^*)/2$ and let
$P=\pi^{\otimes 7}$ act factor by factor on the seventh power.
A superscript $-$ denotes the $(-1)$-eigenspace of $\iota^*$.
The twist $(1)$ places divisor classes in weight zero.
We denote by $[PZ]$ the Betti cycle class after the fixed embedding,
using the K\"unneth identification on the projected space.
For the K3 lattice and cohomological conventions see \cite[Chs.~1, 3]{Huy}.
The anti-invariant lattice $T=H^2(S(\CC),\ZZ(1))^-$ has rank seven.
Choose an oriented integral basis $e_1,\ldots,e_7$ and put
\[
 \Omega=\sum_{\sigma\in\mathfrak S_7}\sgn(\sigma)\,
 e_{\sigma(1)}\otimes\cdots\otimes e_{\sigma(7)},\qquad
 h=\det\big((e_i,e_j)\big)\in R^\times ,
\]
using the cup pairing. For $Z\in C=\CH^7(S_E^7)\otimes R$ one has
\begin{equation}\label{eq:coeff}
 [PZ]=a(Z)\Omega,\qquad
 \vI=a(C)\subset R,\qquad \vI_\ell=\vI\Zl=\ell^{w_\ell}\Zl
 \quad(\ell\text{ odd}).
\end{equation}
We prove these assertions below. We allow $w_\ell=\infty$ for the
zero ideal. Since $P$ is algebraic over $E$, $\vI_\ell$ consists
precisely of the coefficients of pure volume classes represented by
cycles over $E$ with $\Zl$ coefficients. Indeed, comparison
identifies the projected Betti lattice tensored with $\Zl$ with its
\'etale counterpart. Extension of scalars to $\Zl$ preserves the
image, by flatness over the principal ideal domain $R$. The question is whether $\vI=R$.

For $p\ge7$, fix a place of $\Qbar$ above $p$. On the model
constructed in \cref{sec:counts}, let $\specmap_p$ be Chow
specialisation by closure and restriction to the special fibre
\cite[\S20.3]{Ful}, followed by base extension to $\overline{\FF}_p$.
Write $S_p$ for this geometric fibre and $Z_p=\specmap_p(PZ)$.
We use the same place to transport the Betti basis via \'etale
comparison and smooth proper base change at auxiliary primes
different from $p$ \cite{BC}.
Let $F_p$ be the base
change of the $p$-power Frobenius morphism of the model over $\FF_p$.
On $S_p^7$ put $F_p^{\boldsymbol n}=\prod_{j=1}^7 F_p^{n_j}$.
For $p=11$ define
\[
 J_{\boldsymbol n}(Z,Z')=\deg\big(Z_{11}\cdot
             (F_{11}^{\boldsymbol n})^*Z'_{11}\big),\qquad
 \boldsymbol b=(0,0,1,1,2,2,3).
\]
All intersection numbers below belong to $R$. The exponents in
$\boldsymbol n$ are nonnegative integers, and $\boldsymbol 0$
denotes the all-zero tuple. We write $v_\ell$ for the valuation
normalised by $v_\ell(\ell)=1$, with $v_\ell(0)=+\infty$.

\begin{maintheorem}[Two intersections in one fibre]\label{thm:quad}
For all $Z,Z'\in C$,
\begin{equation}\label{eq:bez}
 -59J_{\boldsymbol b}(Z,Z')-935389832J_{\boldsymbol 0}(Z,Z')
       =16h\, a(Z)a(Z').
\end{equation}
Consequently the ideal of the left sides with $Z=Z'$ is $\vI^2$.
For every odd $\ell$, a nonzero value modulo $\ell$ on one cycle
certifies $\vI_\ell=\Zl$. This includes $\ell=11$.
\end{maintheorem}

In characteristic $p=47$ the line $y=12(x+1)$ splits on the cover.
Choose an ordering of the two components over the geometric
fibre. Let $D$ be the difference of the two strict transforms upstairs and put
\[
 \tau=(\pi\otimes\pi)[\Delta_{S_p}],\qquad B_j=(F_p^j\times\id)^*\tau,
 \qquad
 L_j(Z)=\deg\big(Z_p\cdot (D\boxtimes B_1
                          \boxtimes B_1\boxtimes B_j)\big).
\]
Here $[\Delta_{S_p}]$ denotes the diagonal in the Chow group. The symbol
$\boxtimes$ denotes exterior product. Each graph occupies
a different pair of factors.

\begin{maintheorem}[An explicit linear test in one fibre]\label{thm:lin}
There is a common sign $\epsilon\in\{1,-1\}$ such that for every
$Z\in C$,
\[
 L_1(Z)=\epsilon\, 6\cdot 2^{12}\cdot47^2 a(Z),\qquad
 L_3(Z)=\epsilon\,4114\cdot 2^{12}\cdot47^2 a(Z).
\]
In particular the map
\begin{equation}\label{eq:theta}
 \Theta(Z)=\frac{686L_1(Z)-L_3(Z)}{2^{13}\cdot47^2}
\end{equation}
takes values in $R$ and has image $\vI$. For any odd $\ell\ne47$
the valuation of $686L_1(Z)-L_3(Z)$ equals $v_\ell(a(Z))$.
At $\ell=47$ the valuation is larger by exactly two for $a(Z)\ne0$.
\end{maintheorem}

At $3$ the linear combination removes the factor $3$ present in
$L_1$. At $47$ one can use \cref{thm:quad} directly modulo $47$.
Both tests are entirely explicit once the characteristic-zero input
cycle is specified.
Neither assertion replaces $Z_p$ by an arbitrary special-fibre
cycle. This restriction is decisive for interpreting these equalities.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[item/.style={draw=linkgreen!80!black,rounded corners=2pt,
fill=linkgreen!4,align=center,font=\small,text width=4.0cm,minimum height=10mm},
arr/.style={-{Latex[length=1.6mm]},thick,citeblue}]
\node[item] (a) at (0,0) {Point counts and\\ geometric Picard rank};
\node[item] (b) at (5,0) {Hodge group and\\ integral coefficient};
\node[item] (c) at (10,0) {Specialisation of\\ horizontal cycles};
\node[item] (d) at (0,-1.9) {Mixed determinant\\ at $11$};
\node[item] (e) at (5,-1.9) {Two tests for\\ the same ideal};
\node[item] (f) at (10,-1.9) {Divisor and graphs\\ at $47$};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);
\draw[arr] (c.south) -- ++(0,-.35) -| (d.north);
\draw[arr] (c)--(f);\draw[arr] (d)--(e);\draw[arr] (f)--(e);
\end{tikzpicture}
\caption{Both paths evaluate the image of characteristic-zero cycles.}
\end{figure}

\section{The lattice, the orientation and the Frobenius data}\label{sec:counts}
We compute the lattice discriminant and the Frobenius polynomials
before identifying the Hodge line on the seventh power.
\subsection{A smooth model}
The branch divisor has bidegree $(4,4)$. The four lines have four
crossings, and the residual $(2,2)$ curve meets them in four pairs
of points with quadratic discriminants $12,-15,9,-15$ in the order
$x=0,3$, $y=1,3$. Its values at the four crossings are $-2,6,4,6$.
It is smooth in the affine plane and has one node at infinity with
tangent cone $u^2-uv+v^2$, for $u=1/x$, $v=1/y$. Thus the thirteen
nodes are disjoint and ordinary over $\ZZ[1/30]$. Let $Y$ be the blow-up of $\PP^1\times\PP^1$ at those nodes. The strict branch
divisor is smooth of class $-2K_Y$. The double cover is smooth with
trivial canonical bundle and has irregularity zero by the decomposition
of the direct image of its structure sheaf as
$\mathcal O_Y\oplus\mathcal O_Y(K_Y)$. This gives a K3 surface with
good reduction at all $p\ge7$.

The invariant cohomology over $\QQ$ is the pullback of the cohomology
of the quotient $Y$, by transfer. In degree two it is algebraic of
rank $2+13=15$. The complement has rank seven. At every odd prime
the two projectors split the unimodular middle cohomology
orthogonally, so $h$ is a unit in $R$. In fact $h=-2^7$. To see this, let $b:S\to Y$ be the double cover.
The invariant lattice is algebraic by the integral $(1,1)$ theorem,
and $\operatorname{Pic}^0(S)=0$. An invariant line bundle admits a lift of the
involution squaring to one, by rescaling an isomorphism by a complex
constant. Twist by the ramification components on which the lift
acts by $-1$ on the fibres. This kills all stabiliser characters,
so the bundle descends to the quotient. Locally along the branch
one can average a generator to obtain an invariant generator, and
off the branch this is \'etale descent. Thus the invariant lattice is
generated by $b^*\operatorname{Pic}(Y)$ and the five ramification curves. The
classes of their doubles downstairs are the five strict branch
components. Modulo two their coordinates on the exceptional divisors
record incidence with the nodes between distinct components. The
incidence graph is connected, so the only possible nonzero relation
is their full sum, which is indeed $-2K_Y$. The index over the pullback
lattice is therefore $2^4$. The pullback pairing is twice a unimodular
pairing of rank fifteen. Its overlattice has absolute determinant
$2^{15-8}=2^7$. A primitive summand and its orthogonal complement
in a unimodular lattice have the same absolute determinant, by
duality. The signature of $T$ is $(2,5)$, giving the sign.
The anti-invariant projector kills all cohomology outside degree two.

\subsection{Computing the normalised polynomials}
Use geometric Frobenius $G$ on $T_\ell=H^2_{\et}(S_{\Qbar},\Zl(1))^-$
at $p\ne\ell$. Its eigenvalues are those of the pullback $F_p^*$
on the untwisted middle space divided by $p$. It is orthogonal. For
$q=p^j$ and the quadratic character $\eta_q$ extended by zero,
\begin{equation}\label{eq:sum}
 s_j=\Tr((pG)^j)=-2+\sum_{x,y\in\FF_q}\eta_q(f(x,y)).
\end{equation}
Indeed, by the trace formula \cite{TF}, the trace on the anti-invariant space is the point-count
difference between the smooth cover and $Y$. The affine character sum
computes the difference on the singular model there. Each infinity
line away from their common node contributes $-1$, the sum of a
monic quadratic character with distinct roots. This identity follows
by counting $(u-v)(u+v)=c$ with $c\ne0$.
At a rational node the exceptional line is replaced upstairs by
a smooth genus-zero double cover branched at two geometric points.
Each has $q+1$ rational points. Non-rational nodes contribute nothing.
This proves \eqref{eq:sum} for all extensions.

Write $\delta_p=\det G$. The inverse pairs and the parity of the
multiplicities of $\pm1$ give
\[
 \det(X-G)=(X-\delta_p)\Phi_p(X)/p,\qquad
 \Phi_p=pX^6+aX^5+bX^4+cX^3+bX^2+aX+p.
\]
Here $a,b,c$ are a priori rational. For a trial sign $\epsilon$
let $c_0=1$ and compute
\[
 jc_j=-\sum_{i=1}^j c_{j-i}\big(s_i-(\epsilon p)^i\big).
\]
The correct sign satisfies $c_4=p^2c_2$ by reciprocity and then
$(a,b,c)=(c_1,c_2/p,c_3/p^2)$. In \cref{tab:tr} the column
$\Delta'$ gives $c_4-p^2c_2$ for the rejected sign.

\begin{table}[htb]
\centering\small
\begin{tabular}{rrrrrrcr}
\toprule
$p$ & $s_1$ & $s_2$ & $s_3$ & $s_4$ & $\Delta'$ & $\delta_p$ & $(a,b,c)$\\
\midrule
7 & $-1$ & $-13$ & 167 & $-1497$ & 686 & $+$ & $(8,9,8)$\\
11 & $-9$ & $-205$ & 3495 & $-8553$ & 2662 & $+$ & $(20,33,32)$\\
13 & 3 & 35 & $-3405$ & $-74825$ & 30758 & $-$ & $(-16,15,-8)$\\
17 & 11 & 19 & 7451 & 286471 & $-88434$ & $-$ & $(-28,31,-40)$\\
47 & $-53$ & $-2361$ & $-407189$ & & & $-$ & $(6,49,52)$\\
\bottomrule
\end{tabular}
\caption{Untwisted traces. The sign at $47$ follows from the first four rows.}
\label{tab:tr}
\end{table}

For the orientation character take first the rational $2$-adic
representation. Its determinant is quadratic and unramified outside
$2,3,5$ and infinity. The Legendre symbols of $-1,2,3,5$ at the
first four primes in \cref{tab:tr}, encoded by $+1\mapsto0$ and
$-1\mapsto1$, have matrix
\[
 \begin{pmatrix}1&0&1&1\\1&1&0&0\\0&1&0&1\\0&0&1&1\end{pmatrix}
\]
of determinant $-1$. Every such quadratic character is a product
of the four indicated characters. The signs therefore give
$\delta_p=(\frac{-6}{p})$, including at $47$. Independence of traces
at good primes for every exponent follows from \eqref{eq:sum}.
Newton identities and Chebotarev give this same global character
for every coefficient prime. Thus $E$ is the orientation field.

\subsection{Picard rank and the volume line}
Put $R_p(Y)=pY^3+aY^2+(b-3p)Y+c-2a$, so
$\Phi_p(X)=X^3 R_p(X+X^{-1})$.
\begin{table}[htb]
\centering
\begin{tabular}{rrrr}
\toprule
$p$ & $\Phi_p(1)$ & $\Phi_p(-1)$ & $\disc R_p$\\
\midrule
7 & 56 & 8 & $2^6\cdot5\cdot269$\\
11 & 160 & 16 & $2^6\cdot733$\\
47 & 256 & 128 & $2^{14}\cdot1987$\\
\bottomrule
\end{tabular}
\caption{Factors governing separability away from $p$.}
\label{tab:disc}
\end{table}
For each row in \cref{tab:disc} the polynomial $\Phi_p$ is irreducible
over $\QQ$ and has no root of unity. For a short verification, the
cubic $R_p$ is irreducible by the rational root test (check
$\pm m/n$ for $m\mid |c-2a|$, $n\mid p$).
For a root $y$ of the cubic the norm of $y^2-4$ is
$-\Phi_p(1)\Phi_p(-1)/p^2<0$, so $X^2-yX+1$ remains irreducible
over $\QQ(y)$. A root of unity would have integral monic minimal
polynomial, whereas $a/p\notin\ZZ$.

\begin{proposition}\label{prop:pic}
The geometric Picard rank of $S$ is fifteen and
$[PZ]=a(Z)\Omega$ with $a(Z)\in R$ for every $Z\in C$.
\end{proposition}
\begin{proof}
Suppose the anti-invariant geometric divisor space is nonzero.
At both $7$ and $11$ it embeds by specialisation in the unique
root-of-unity eigenspace, since divisors have finite Galois orbit.
It is a line, necessarily nondegenerate since the simple
eigenvalue $\delta_p$ pairs only with itself and the full form
is perfect. Its orthogonal complement $W$ in $T\otimes\QQ_5$
must consequently have the same determinant square class in the two
reductions. On that complement $G-G^{-1}$ is invertible and
skew-adjoint, so the determinant of its product with the Gram
matrix is a square by the Pfaffian. Since $\det(G|_W)=1$, this
forces the square class of $\det W$ to be
$\Phi_p(1)\Phi_p(-1)$. Explicitly, write $H_W$ for the Gram
matrix and $U=(G-G^{-1})|_W$. Then
\[
 \det(H_W)\det(U)=\operatorname{Pf}(H_W U)^2,\qquad
 \det(U)=\frac{\Phi_p(1)\Phi_p(-1)}{p^2}.
\]
The last equality uses $G-G^{-1}=G^{-1}(G-1)(G+1)$ on six dimensions.
The two products are $448$ and $2560$, whose valuations at $5$
have opposite parity. This contradiction proves the rank assertion.

The rational transcendental Hodge structure is now $T_\QQ$.
By Zarhin's theorem \cite{Zar}, its endomorphism field is totally
real or CM. The prime dimension rules out CM, and degree seven is
impossible since complex conjugate Hodge lines would lie in the same
one-dimensional eigenspace for a totally real field. Hence the field
is $\QQ$ and the Hodge group, the smallest rational algebraic
subgroup containing the Hodge circle, is $\SO(T_\QQ)$. In an orthonormal
basis over $\CC$, simultaneous changes of two signs force an
invariant tensor of length seven to have all seven multiplicities
odd, hence all equal to one. Permutations corrected by a sign to
give determinant one force the coefficients to alternate.
Conversely the alternating tensor is fixed. Thus the projected
cycle class lies on the rational volume line. Primitivity of the
signed sum and integrality of $P$ over $R$ give \eqref{eq:coeff}.
\end{proof}

\section{A permanent criterion in arbitrary rank}
Let $M$ be a free module of rank $d\ge1$ over a discrete valuation ring
$A$ with residue characteristic $\ell>0$. Let its symmetric form
have Gram determinant $h_M$ in a fixed basis. Write $\omega$ for
the corresponding alternating sum, and let $u$ be an endomorphism
with eigenvalues $\alpha_1,\dots,\alpha_d$ counted with multiplicity
in an algebraic closure of the fraction field. Put
\[
 Q_{\boldsymbol n}=
 \per(\alpha_i^{n_j})_{i,j=1}^d
 =\sum_{\sigma\in\mathfrak S_d}\prod_{j=1}^d
 \alpha_{\sigma(j)}^{n_j},\qquad n_j\ge0.
\]

\begin{theorem}\label{thm:permanent}
One has
\[
 \left\langle\omega,(\bigotimes_{j=1}^d u^{n_j})\omega\right\rangle
 =h_M Q_{\boldsymbol n},\qquad
 Q_{\boldsymbol n}=[z_1\cdots z_d]\det\Big(\sum_j z_j u^{n_j}\Big).
\]
The ideal of the $Q_{\boldsymbol n}$ in $A$ is generated by the
values with $0\le n_j<d$. It is the unit ideal precisely when
every root of the residual characteristic polynomial over the
algebraic closure of the residue field has multiplicity less than
$\ell$. This includes endomorphisms with nontrivial Jordan blocks.
\end{theorem}
\begin{proof}
Writing $H$ for the Gram matrix, the pairing expands as the sum
over two permutations $\sigma,\rho$ of
$\sgn(\sigma)\sgn(\rho)\prod_j (Hu^{n_j})_{\sigma(j),\rho(j)}$.
This is the square-free coefficient in $\det(\sum_j z_j Hu^{n_j})$,
by assigning the variables bijectively to the columns. Factor out
$\det H$ and triangularise $u$ over the algebraic closure to obtain
the permanent. Cayley--Hamilton and multilinearity give the finite
range.

Pass to the algebraic closure of the residue field. A block of $m$
equal rows makes the permanent divisible by $m!$ as a polynomial in
the row entries, by its free action on the permutations being summed.
Thus multiplicity at least $\ell$ forces every reduction to vanish.
Conversely for each distinct residual root $\beta$ take its Lagrange
indicator polynomial on the set of distinct roots. Use its column
of values $m_\beta$ times, where $m_\beta$ is the multiplicity.
After permutations the matrix has diagonal blocks of ones and
zeros elsewhere, giving $\prod_\beta m_\beta!\ne0$. Since the
polynomials have degree less than $d$, multilinearity shows that
some original permanent was nonzero modulo the maximal ideal.
\end{proof}

\begin{proof}[Proof of \cref{thm:quad}]
In our smooth proper model, specialisation preserves products and
degrees by compatibility with refined intersection and proper
pushforward \cite[\S20.3]{Ful}. For the cycle class comparison, take
the closure of each integral component over the local base. It is
flat over that discrete valuation ring, since its local rings have
no torsion over the base. Its class restricts on the two geometric
fibres to the classes of the corresponding cycles with their
intersection multiplicities, by compatibility of cycle classes
with the Gysin map for the special fibre. The two restrictions agree
under smooth proper base change \cite{BC}. This construction is linear
and commutes with the involution. Use comparison at
any auxiliary prime distinct from $11$. The specialised projection has
class $a(Z)\Omega$ and $\Omega$ retains its Gram determinant factor
$h$. The relevant endomorphism on the middle space is $u=11G$,
since we use the actual pullback of the Frobenius morphism with
the Tate coefficient kept constant. Hence
\[
 J_{\boldsymbol n}(Z,Z')=h\,a(Z)a(Z')Q_{\boldsymbol n}.
\]
Both sides are rational numbers, so the identity also controls their
$11$-adic valuations without requiring an integral comparison at $11$.
The polynomial $(X-11)11^5\Phi_{11}(X/11)$ is
\begin{align*}
 X^7+9X^6+143X^5-121X^4+1331X^3
 -190333X^2-1449459X-19487171.
\end{align*}
Let $t_m$ be its root power sums, with $t_0=7$. For a shorter tuple
$\boldsymbol c$ let $U(\boldsymbol c)$ denote the sum over
\emph{injections} from its positions to the seven roots, counted by
index. Starting with $U(())=1$ use
\[
 U(m,\boldsymbol c)=t_m U(\boldsymbol c)
       -\sum_{i=1}^{|\boldsymbol c|} U(\boldsymbol c+m\boldsymbol e_i).
\]
The subtractions remove the mutually exclusive collisions of the new
position with each old one. Newton identities through degree nine and
this recursion give
\[
 Q_{\boldsymbol 0}=5040,\qquad
 Q_{\boldsymbol b}=-79904487344,\qquad
 -59 Q_{\boldsymbol b}-935389832 Q_{\boldsymbol 0}=16.
\]
This proves \eqref{eq:bez}. The coefficient $16h$ is invertible in $R$.
The ideal generated by squares of the $a(Z)$ equals $\vI^2$ by
polarisation over $R$, proving the remaining claims.
\end{proof}

\section{A linear formula with no factorial}
Set $p=47$. Along $y=12(x+1)$ in characteristic $47$,
\[
 y-1=12(x-3),\qquad y-3=12(x-11),\qquad
 x^2+y^2-xy-3=-8x(x-11).
\]
Thus the restricted equation is
$w^2=23x^2(x-3)^2(x-11)^2$.
The graph passes through precisely four nodes, at $x=0,3,11,\infty$.
At each the total intersection multiplicity is two, since the
branch has bidegree $(4,4)$ and the three finite multiplicities are
two. After the blow-ups the graph is disjoint from the branch.
The double cover over it consists of two disjoint rational curves
$C_+$ and $C_-$ given generically by the two choices of $\sqrt{23}$.
Since $23$ is a nonsquare, they are exchanged by Frobenius and
defined over $\FF_{47^2}$. The involution exchanges them as well.
By adjunction $D=C_+-C_-$ has $d=(D,D)=-4$. This supplies the
anti-invariant divisor explicitly without invoking the Tate conjecture.
By \cref{tab:disc} and the absence of cyclotomic roots in $\Phi_{47}$
its line exhausts the anti-invariant geometric divisor space.

\begin{proof}[Proof of \cref{thm:lin}]
Extend the auxiliary coefficient field at a prime different from $p$
to split $G$. Use the basis
\[
 D,e'_1,f'_1,e'_2,f'_2,e'_3,f'_3
\]
of eigenvectors, the last six in dual hyperbolic pairs with
eigenvalues $\lambda_i,\lambda_i^{-1}$. Orthogonality and the
simple spectrum ensure the asserted pairing. The Gram determinant is
$-d$, so $\Omega$ is $\kappa$ times the alternating sum of this basis
with $\kappa^2=-h/d$. The diagonal on the projected space is the
inverse form, hence
\[
 [B_j]=p^j\Big(\frac{\delta_p^j}{d}D\otimes D+
 \sum_{i=1}^3(\lambda_i^j e'_i\otimes f'_i+
              \lambda_i^{-j}f'_i\otimes e'_i)\Big).
\]
In the pairing against the alternating tensor the first slot forces
$D$ and the other three blocks must select different pairs.
Swapping two blocks of length two has positive sign, whereas reversing
one ordered pair contributes a minus sign. Hence the sum over the
assignments of pairs is a permanent. Set $y_i=\lambda_i+\lambda_i^{-1}$,
$r_i=\lambda_i-\lambda_i^{-1}$ and
$V_j(y_i)=(\lambda_i^j-\lambda_i^{-j})/r_i$. We get, up to a sign
independent of $j$ and $Z$,
\[
 L_j(Z)=a(Z)\kappa d\,p^3\Big(\prod_i r_i\Big) K_j,\qquad
 K_j=2p^{j-1}\sum_{i=1}^3 V_j(y_i).
\]
Indeed fixing the pair in the last graph leaves two permutations of
the other two. Also
\[
 \prod_i r_i^2=\prod_i(y_i^2-4)
        =-\Phi_p(1)\Phi_p(-1)/p^2.
\]
It follows that the square of the common factor $\kappa d\,p^3\prod_i r_i$
is $hd\,p^4\Phi_p(1)\Phi_p(-1)=2^{24}\cdot47^4$.
Since $V_1=1$ and $V_3(Y)=Y^2-1$, Vieta's relations for $R_p$ give
\[
 K_1=6,\qquad
 K_3=2p^2\big((6/p)^2-2(49-3p)/p-3\big)=4114.
\]
The sign of the common factor depends on the basis and the chosen
comparison, and is fixed throughout. The identities hold as rational
equalities by the same comparison as in \cref{thm:quad}. Finally
$686\cdot6-4114=2$, proving \eqref{eq:theta} and the assertions.
\end{proof}

\begin{corollary}[A necessary condition for simultaneous lifting]\label{cor:specialisation}
Let $U_{11}$ and $U_{47}$ be proposed specialisations of the same
projected cycle. Form $J$ and $L$ using these classes in place of
$Z_{11}$ and $Z_{47}$. Then
\[
 59J_{\boldsymbol b}+935389832J_{\boldsymbol 0}
 =2^{11}\left(\frac{686L_1-L_3}{2^{13}\cdot47^2}\right)^2,
 \qquad 2057 L_1=3 L_3 .
\]
In particular the first expression lies in $2^{11} R^2$, where
$R^2$ here denotes the set of squares in $R$.
\end{corollary}
\begin{proof}
Apply \cref{thm:quad,thm:lin} with $Z'=Z$ and $h=-2^7$.
\end{proof}

\section{What remains to be lifted}
There is a concrete distinction between a functional on the volume
line and a horizontal cycle spanning it. For $r\ge0$ put
$v_r=\Omega\otimes\tau_0^{\otimes r}$, where $\tau_0$ is the inverse
form of $T$ in characteristic zero. A Hodge functional here means
an $R$-linear map $(T\otimes R)^{\otimes(7+2r)}\to R$ whose
rational extension respects the weight-zero Hodge structures. Evaluate integral Hodge
functionals on $v_r$ over $R$, and separately use only functionals
represented by cycles over $E$ via the cup pairing. The two resulting evaluation ideals are
\begin{equation}\label{eq:trace}
              7!\,R \quad\text{and}\quad 7!\,\vI.
\end{equation}
Indeed contraction of the last $2r$ inputs with $\tau_0$ reduces to
seven slots, preserving algebraicity because $\tau_0$ is the projected
diagonal. The Hodge functionals there are multiples of $\Omega$
under the perfect pairing over $R$ by \cref{prop:pic}. Its square
is $7!h$. Conversely apply a seven-slot functional to positions
$1,\ldots,6,7+2r$ and pair the successive positions
$(7,8),(9,10),\ldots,(5+2r,6+2r)$. Each evaluation against an inverse
form returns the identity on the open slot, with no factor of the
rank. This proves \eqref{eq:trace} for every $r$. Likewise applying
$(1-\iota^*)^{\otimes7}$ and passing to the exterior quotient
as in \cite[\S13.1]{XV} gives coefficient $2^7 7!a(Z)$.
Indeed the first operation equals $2^7P$ and each of the $7!$
signed summands maps to the same exterior basis vector.

The special-fibre functionals escape \eqref{eq:trace} because they
can distinguish Frobenius eigenlines. For example $D$ itself cannot
lift to an anti-invariant divisor on $S$ by \cref{prop:pic}.
Even the product of $D$ with three graphs used here is not a volume
class. Its first factor is confined to a line, whereas contraction
of the first slot of $\Omega$ gives an injection from the full dual
space. This rules out simply lifting that product with the prescribed
class. A cycle realising a unit of $\Theta$ would solve the odd problem
over $E$. The present argument determines the functional and its
normalisation, leaving its image on horizontal cycles unevaluated.

For comparison, \cite[Theorem~D]{XV} asserts rational algebraicity
over the orientation field. Using that assertion would give a cycle
of nonzero coefficient after clearing denominators. This would
imply primitivity away from a finite set of odd primes, without
specifying that set. Neither specialisation formula uses this input.

\begin{question}
Can one exhibit explicitly a cycle $Z\in C$ with $\Theta(Z)\ne0$? If so, for which
odd primes $\ell$ can one arrange $v_\ell(\Theta(Z))=0$? In
particular, is $\vI=R$?
\end{question}
The first question asks for a concrete representative over $E$. The
second asks for primitivity one prime at a time. Since the image is
an ideal in $R$, a positive answer at every odd prime would imply
the existence of a single $R$-cycle of coefficient one.

\section*{Code and reproducibility}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883709}{10.5281/zenodo.25883709}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The data file \file{volume_counts.txt} records $p,j,p^j$, a modulus
code and the affine sum before subtracting two. The script
\file{volume_test.py} verifies the tables and constants with exact
arithmetic. The option \file{--recount} compiles
\file{volume_count.cpp} with a C++17 compiler and recomputes the
nineteen sums. The program uses
$4(x^2+y^2-xy-3)=(2y-x)^2+3x^2-12$, tables of quadratic characters
and Frobenius orbits in the outer variable. The independent check in
the grid directory with \file{StripPairs.cu} uses the transposed
identity $(2x-y)^2+3y^2-12$ for $1\le j\le3$ at the twelve primes
from $7$ to $47$ and at $79$. Across $269\,266\,262\,151$ affine
pairs the two algorithms give the same $39$ traces, including
$37,5319,962629$ in characteristic $79$. For the latter computation
use the three extension degrees in the separate grid dataset.
These checks concern the constants. No intersection against an
unknown horizontal cycle is included.

\section*{Disclosure of AI assistance}
OpenAI ChatGPT and Codex assisted with the mathematical development, drafting,
programming and checks of this research manuscript. Independent
mathematical review remains necessary.


\begin{thebibliography}{999}
\raggedright
\bibitem{Huy} D.~Huybrechts, \emph{Lectures on K3 Surfaces},
Cambridge Studies in Advanced Mathematics 158, Cambridge University Press, 2016.

\bibitem{Ful} W.~Fulton, \emph{Intersection Theory}, second edition,
Ergebnisse der Mathematik und ihrer Grenzgebiete, vol.~2, Springer, 1998.

\bibitem{BC} The Stacks Project Authors, \emph{\'Etale cohomology},
\extlink{https://stacks.math.columbia.edu/tag/0EYU}{smooth base change}
and \extlink{https://stacks.math.columbia.edu/tag/0F0A}{applications}.

\bibitem{TF} The Stacks Project Authors, \emph{The trace formula},
\extlink{https://stacks.math.columbia.edu/tag/03UY}{Tag 03UY},
Theorem 64.20.2.

\bibitem{Zar} Yu.~G.~Zarhin, \emph{Hodge groups of K3 surfaces},
J. Reine Angew. Math. \textbf{341} (1983), 193--220.
\extlink{https://doi.org/10.1515/crll.1983.341.193}{doi:10.1515/crll.1983.341.193}

\bibitem{XV} S.~Pineda Montoya and V.~Men\dj u\v{s}i\'c,
\emph{Elliptic Chow projectors on reciprocal threefolds and cycles on
their powers}, \extlink{https://hexagonmath.org/pdf/2612.10043v1}{Hexagon
preprint 2612.10043v1} (2026).
\bibitem{CodeZenodo}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reproducibility supplement to ``Specialisation tests for the integral volume class of a K3 surface of Picard rank fifteen''},
software and verification materials, Zenodo, reserved DOI
\href{https://doi.org/10.5281/zenodo.25883709}{10.5281/zenodo.25883709}.
\end{thebibliography}
\end{document}